\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[left=28mm,right=28mm,top=26mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=blue,
  pdftitle={A Deterministic LLL-type Reduction Algorithm with
            Condition-Number-Free Bit Complexity},
  pdfauthor={Jianwei Li}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\so}{\widetilde{O}}
\newcommand{\tp}{^{\mathsf{T}}}
\newcommand{\lat}{\mathcal{L}}
\DeclareMathOperator{\lfspread}{lfspread}
\DeclareMathOperator{\fspread}{fspread}
\DeclareMathOperator{\Pot}{Pot}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\cond}{cond}
\newcommand{\kcol}{\kappa_{\mathrm{col}}}
\newcommand{\krow}{\kappa_{\mathrm{row}}}
\newcommand{\norm}[1]{\lVert #1 \rVert}
\newcommand{\dt}{\lvert\det B\rvert}
\newcommand{\hmax}{\max\nolimits_i H_{ii}}

\begin{document}

\title{A Deterministic LLL-type Reduction Algorithm\\
       with Condition-Number-Free Bit Complexity}
\author{Jianwei Li\\[2pt]
  \small\texttt{lijianweithu@gmail.com}}
\date{30 December 2026}
\maketitle

\begin{abstract}
Let $B\in\Z^{n\times n}$ be nonsingular, with $\beta$ the bit length of its
largest column norm. Zhou, Wang and Wang recently gave a deterministic bound
$\so(n^{\omega}(1+\log\kcol(B)))$ for LLL-type reduction, governed by the
optimally column-scaled condition number. It is far sharper on well-conditioned
input than the $O(n^{4+\varepsilon}\beta^{1+\varepsilon})$ of Neumaier and
Stehl\'e, but it measures the basis supplied rather than the lattice: over the
integers $\log\kcol(B)$ reaches $\Theta(n\beta)$, and even $\Z^n$ has bases
attaining it.

One call to a deterministic Hermite normal form replaces the condition number by
a lattice invariant. Each off-diagonal entry of the Hermite form $H$ is reduced
below the diagonal entry of its own row, so the triangular estimate of Saruchi,
Morel, Stehl\'e and Villard applies with $\eta=1$; since the pivots are positive
integers it yields $\log\kcol(H)\le\log_2\hmax+O(n)$ for every input. Running
the algorithm of Zhou, Wang and Wang on $H$ therefore costs
\[
  \so\bigl(n^{\omega+o(1)}\beta+n^{\omega}(\log_2\hmax+n)\bigr),
\]
a bound in $n$ and $\beta$ alone, with no condition number and no estimation
step.

The worst case of this bound is $\so(n^{\omega+1+o(1)}\beta)$, which is what the
bound of Zhou, Wang and Wang already yields on arbitrary integer input at the
same exponent $\omega$; what is new is its sensitivity to the Hermite pivots.
The two routes are incomparable, so dovetailing them gives a bound in
$\min\{\log\kcol(B),\log_2\hmax\}$ that dominates both. On $q$-ary lattices ---
those of SIS, LWE and NTRU --- every pivot divides $q$, and the cost is
$\so(n^{\omega+o(1)}\beta)$ for any basis, a factor $n^{1-o(1)}$ below the direct
route on a badly presented one.

We also show that the transform taking the input to the reduced basis can need
$\Omega(n^3\beta)$ bits where the basis itself needs $O(n^2)$, and we isolate a
pre-conditioning question whose answer would give $\so(n^{\omega}\beta)$.
\end{abstract}



\section{Introduction}

A Euclidean lattice is the set $\lat(B)=B\Z^n$ of integer combinations of the
columns of a full-column-rank matrix $B$. Lattice reduction replaces $B$ by
another basis of the same lattice whose vectors are short and nearly orthogonal;
the LLL algorithm \cite{LLL82} does this in polynomial time with an exponential
approximation factor.

Throughout, $B=(b_1\mid\cdots\mid b_n)\in\Z^{n\times n}$ is nonsingular and
$\beta=\max\{1,\lceil\log_2\max_i\norm{b_i}_2\rceil\}$. We write
$\omega\in(2,3]$ for an admissible exponent of matrix multiplication, and $\so$
for a bound up to polylogarithmic factors in $n$ and in the bit lengths.
Following \cite{NS16} we assume $\beta=\Omega(n)$, since otherwise the input
already meets the LLL output guarantee.

\subsection{The state of the art}

For integer input the fastest provable bound has been that of Neumaier and
Stehl\'e \cite{NS16},
\[
  O\bigl(n^{4+\varepsilon}\beta^{1+\varepsilon}\bigr)
  \qquad\text{for every }\varepsilon>0,
\]
obtained by recursive blocking with a backwards sweep. It uses fast integer
arithmetic but not fast matrix multiplication, and factorizes as $n^3$
two-dimensional leaf reductions, each at the $\Theta(n\beta)$ precision forced by
the exact Gram--Schmidt coefficients.

Faster bounds hold under hypotheses on the input. Kirchner, Espitau and Fouque
\cite{KEF21} give $\so(n^\omega C)$ with
$C>\log(\norm{B}_2\norm{B^{-1}}_2)$, under a heuristic on the Gram--Schmidt
profile that fails for NTRU and Coppersmith lattices; Ryan and Heninger
\cite{RH23} weaken the heuristics and obtain $\so(n^\omega(C+n))$. Zhou, Wang and
Wang \cite{ZWW26} remove the heuristics altogether and replace $C$ by a sharper
measure:
\begin{equation}\label{eq:zww}
  \so\bigl(n^{\omega}(1+\log\kcol(B))\bigr),
  \qquad
  \kcol(B)=\inf_{D>0\ \mathrm{diagonal}}\kappa_2(BD).
\end{equation}
Theirs is the right measure because the precision a QR factorization needs is
invariant under column scaling \cite{CSV12,SMSV14}, and so should the bound be.

Bound \eqref{eq:zww} is not a bound in $n$ and $\beta$ alone, and over the
integers its worst case is attained.

\begin{proposition}\label{prop:kcolworst}
For nonsingular $B\in\Z^{n\times n}$ one has $\log\kcol(B)\le
n\beta+\tfrac{n}{2}\log_2 n$, and some integer bases attain
$\log\kcol(B)=\Theta(n\beta)$. The worst case of \eqref{eq:zww} over integer
input is therefore $\so(n^{\omega+1}\beta)$.
\end{proposition}

\begin{proof}
Take $D=\diag(\norm{b_i}_2^{-1})$ and $B'=BD$, so
$\sigma_{\max}(B')\le\norm{B'}_F\le\sqrt n$. From $\lvert\det B\rvert\ge1$ we get
$\lvert\det B'\rvert\ge2^{-n\beta}$, whence
\[
  \sigma_{\min}(B')\ \ge\ \frac{\lvert\det B'\rvert}{\sigma_{\max}(B')^{\,n-1}}
  \ \ge\ 2^{-n\beta}n^{-(n-1)/2}
\]
and $\kcol(B)\le\kappa_2(B')\le2^{n\beta}n^{n/2}$. The family of
Theorem~\ref{thm:lower}, for which $\cond_1(B)=2^{\Theta(n\beta)}$, attains the
bound.
\end{proof}

For $\omega<3$ this already improves on \cite{NS16} by a factor $n^{3-\omega}$,
so \eqref{eq:zww} together with Proposition~\ref{prop:kcolworst} is the first
unconditional improvement on \cite{NS16} for arbitrary integer input. At
$\omega=3$ it degrades to $\so(n^4\beta)$ and matches \cite{NS16}, and the
question of a bound in $n$ and $\beta$ alone improving on $n^4\beta$ without fast
matrix multiplication remains open.

What Proposition~\ref{prop:kcolworst} does not supply is any sensitivity to the
input beyond its size. The estimate is attained, and attained by bases of
lattices as simple as $\Z^n$ (Proposition~\ref{prop:incomp}), so \eqref{eq:zww}
can be defeated by presentation alone. That is what this paper addresses.

\subsection{Results}

Our starting point is an observation about the Hermite normal form: the
triangular conditioning estimate of \cite{SMSV14} applies to it, and the
integrality of its pivots turns that estimate into a bound on the lattice. Write $H=BU_0$ for the upper-triangular Hermite form, so
$H_{ii}>0$ and $0\le H_{ji}<H_{jj}$ for $j<i$.

\begin{lemma}[Conditioning of a Hermite form]\label{lem:kcol}
With $H$ as above,
\[
  \cond_1(H)\ \le\ n^2 2^{\,n-2}\hmax,
  \qquad
  \kcol(H)\ \le\ n^3 2^{\,n-2}\hmax .
\]
In particular $\log\kcol(H)\le\log_2\hmax+n+3\log_2 n\le\log_2\dt+O(n)$.
\end{lemma}

The Hermite reduction condition bounds each off-diagonal entry by the diagonal
entry of \emph{its own row}, so dividing row $j$ by $H_{jj}$ leaves a
unit-triangular matrix with entries below one. All that survives is the ratio
$\hmax/\min_j H_{jj}$, and the denominator is a positive integer. Since $H$ is
also its own exact QR factor (Lemma~\ref{lem:selfqr}), one Hermite normal form
supplies a basis of $\lat(B)$ whose entire numerical behaviour is governed by the
single computable integer $\log_2\hmax$, with no condition estimation anywhere.

\begin{theorem}[Main]\label{thm:main}
Let $B\in\Z^{n\times n}$ be nonsingular, fix $\delta=2^{-k_\delta}$ and
$\varepsilon_{\mathrm{out}}=2^{-k_{\mathrm{out}}}$ with $k_\delta,
k_{\mathrm{out}}\ge2$, and put $a=\tfrac12\log_2(4/3)+2\delta$. A deterministic
algorithm computes $U\in\mathrm{GL}_n(\Z)$ and a numerical approximation
$\widetilde C$ of the basis $C=HU$ of $\lat(B)$, whose QR factorization $C=QR$
with positive diagonal satisfies
\[
  \lfspread(R)\le a(n-1),
  \qquad
  \norm{c_1}_2\le2^{a(n-1)}\lambda_1(\lat(B)),
\]
in
\[
  \so\bigl(n^{\omega+o(1)}\beta+n^{\omega}(\log_2\hmax+n)\bigr)
  \ \subseteq\ \so\bigl(n^{\omega+1+o(1)}\beta\bigr)
\]
bit operations, where $\hmax\le\dt$. Dovetailing with the condition estimator of
\cite{ZWW26} gives
\[
  \so\Bigl(n^{\omega+o(1)}\beta
  +n^{\omega}\bigl(1+\min\{\log\kcol(B),\,\log_2\hmax\}+n\bigr)\Bigr)
\]
for a reduced basis of $\lat(B)$ together with a unimodular transform relative to
$B$ on the direct route and relative to $H$ on the Hermite route.
\end{theorem}

The algorithm is a Hermite normal form followed by the reduction of
\cite{ZWW26}, run unmodified.

The worst case of Theorem~\ref{thm:main} coincides with that of \eqref{eq:zww}:
both are $\so(n^{\omega+1+o(1)}\beta)$, and by Proposition~\ref{prop:kcolworst}
neither needs the Hermite form to get there. The content of
Theorem~\ref{thm:main} is the first bound, governed by $\hmax$, an invariant of
$\lat(B)$ computable in matrix-multiplication time, where \eqref{eq:zww} is
governed by $\kcol(B)$, a property of the basis supplied that a presentation can
inflate to $2^{\Theta(n\beta)}$ on any lattice. Proposition~\ref{prop:incomp}
shows that the two are incomparable, so the dovetailed bound is strictly
stronger than either.

On $q$-ary input the gain is larger. Every pivot of $H$ then divides $q$, so
$\log_2\hmax\le\log_2 q$ however large the determinant, and the bound becomes
$\so(n^{\omega+o(1)}\beta)$: matrix multiplication time, for the lattices of SIS,
LWE and NTRU presented in any basis (Corollary~\ref{cor:qary}).

Neither route subsumes the other, so the dovetailed form is not a convenience.

\begin{proposition}[Incomparability]\label{prop:incomp}
There are families $B_n^{(1)},B_n^{(2)}\in\Z^{n\times n}$ with entries of bit
length $O(\beta)$ such that
\[
  \begin{aligned}
    \log\kcol(B_n^{(1)}) &= O(n\log n), &\qquad
    \log_2\lvert\det B_n^{(1)}\rvert &= \Theta(n\beta);\\
    \log\kcol(B_n^{(2)}) &= \Theta(n\beta), &\qquad
    \det B_n^{(2)} &= 1 .
  \end{aligned}
\]
On the first, \eqref{eq:zww} is smaller by a factor $\beta$; on the second,
Theorem~\ref{thm:main} is smaller by a factor $n^{1-o(1)}$.
\end{proposition}

One might hope that Lemma~\ref{lem:kcol} is lossy, and that the Hermite form in
fact makes $\kcol$ small outright. It does not.

\begin{proposition}[Lemma~\ref{lem:kcol} is sharp]\label{prop:qary}
Let $q\ge2$, let $0\le k<q$, and let
$H=\bigl(\begin{smallmatrix}q&k\\0&1\end{smallmatrix}\bigr)$, the Hermite form of
the two-dimensional $q$-ary lattice $\{(x,y):x\equiv ky\bmod q\}$. Then
\[
  \kcol(H)=k+\sqrt{1+k^2},
\]
so $\log\kcol(H)=\beta+1-o(1)$ when $k=q-1=2^{\beta}-1$, matching
Lemma~\ref{lem:kcol} up to its additive $O(n)$. The row-scaled condition number
of any Hermite form, by contrast, satisfies $\log\krow=O(n)$
\textup{(Lemma~\ref{lem:krow})}.
\end{proposition}

Finally we record the cost of the transform, the one place where a cubic lower
bound is unconditional.

\begin{theorem}[Cost of the transform]\label{thm:lower}
For every $n\ge4$ and $\beta\ge2$ there is $B\in\Z^{n\times n}$ with
$\norm{B}_{\max}<2^{\beta}$ such that
\begin{enumerate}[label=(\roman*),nosep]
  \item the Gram--Schmidt profile of $B$ is constant, $\norm{b^*_i}_2=1$ for all
    $i$, so $B$ satisfies the Lov\'asz condition at every index;
  \item $\lat(B)=\Z^n$, of which $I_n$ is an LLL-reduced basis; and
  \item the transform $S=B^{-1}$ taking $B$ to $I_n$ needs $\Omega(n^3\beta)$
    bits in the entrywise binary encoding.
\end{enumerate}
An algorithm returning that transform therefore uses $\Omega(n^3\beta)$ bit
operations, whereas the reduced basis itself occupies $O(n^2)$ bits.
\end{theorem}

\subsection{Comparison}

Table~\ref{tab:cmp} collects the bounds up to polylogarithmic factors; here
$C>\log(\norm{B}_2\norm{B^{-1}}_2)$.

\begin{table}[ht]
\centering
\caption{Bit complexity of LLL-type reduction for nonsingular square integer
input. The last row assumes $q$-ary input with $\det\lat=q^{\Omega(n)}$.}
\label{tab:cmp}
\begin{tabular}{llll}
\toprule
Reference & Bit complexity & First vector & Provable \\
\midrule
\cite{LLL82}  & $n^5\beta^2$ & $2^{(n-1)/2}\lambda_1$ & yes \\
\cite{NgS09}  & $n^4\beta(\beta+n)$ & $2^{O(n)}\lambda_1$ & yes \\
\cite{KS01}   & $n^3\max\{n,\beta\}^2$ & $2^{O(n\log n)}\det^{1/n}$ & yes \\
\cite{NSV11}  & $n^5\beta$ & $2^{O(n)}\lambda_1$ & yes \\
\cite{NS16}   & $n^{4+\varepsilon}\beta^{1+\varepsilon}$ &
  $(4/3)^{n/4+O(1)}\det^{1/n}$ & yes \\
\cite{KEF21}  & $n^\omega C$ & $2^{O(n)}\lambda_1$ & no \\
\cite{RH23}   & $n^\omega(C+n)$ & $2^{O(n)}\lambda_1$ & no \\
\cite{ZWW26}  & $n^\omega(1+\log\kcol(B))$ & $2^{O(n)}\lambda_1$ & yes \\
Thm~\ref{thm:main} & $n^{\omega+o(1)}\beta+n^{\omega}(\log_2\hmax+n)$ &
  $2^{O(n)}\lambda_1$ & yes \\
Cor.~\ref{cor:qary} & $n^{\omega+o(1)}\beta$ &
  $2^{O(n)}\lambda_1$ & yes \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:cmp} is adapted from \cite[Table 1, p.~5]{ZWW26}, which is
distributed under the Creative Commons Attribution 4.0 licence
(\url{https://opencryptology.org/2026/2541}). Its first eight rows are theirs,
unchanged except that we write $\lambda_1$ and $\det{}^{1/n}$ for their
$\lambda_1(\Lambda)$ and $\det(\Lambda)^{1/n}$; the rows for
Theorem~\ref{thm:main} and Corollary~\ref{cor:qary} are new here.

\subsection{Organization}

Section~\ref{sec:prelim} fixes notation. Section~\ref{sec:tri} proves
Lemmas~\ref{lem:selfqr} and \ref{lem:kcol} and the potential budget.
Section~\ref{sec:main} proves Theorem~\ref{thm:main}, records the properties of
the output basis, and treats $q$-ary lattices. Section~\ref{sec:limits} proves
Propositions~\ref{prop:incomp} and \ref{prop:qary} and delimits the method.
Section~\ref{sec:opt} proves Theorem~\ref{thm:lower} and discusses optimality,
Section~\ref{sec:remarks} records two related observations, and
Section~\ref{sec:open} lists open questions.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Lattices and orthogonalization.}
For nonsingular $A\in\R^{n\times n}$ let $A=QR$ be the QR factorization with
$Q\tp Q=I$ and $R$ upper triangular with $R_{ii}>0$. The Gram--Schmidt vectors
satisfy $\norm{a^*_i}_2=R_{ii}$, and $A$ is \emph{size-reduced} when
$\lvert\mu_{ji}\rvert=\lvert R_{ji}\rvert/R_{jj}\le1/2$ for $j<i$.

\paragraph{Forward spread and potential.}
Following \cite[\S2.3]{ZWW26}, for positive-diagonal upper triangular $R$ put
\[
  \fspread(R)=\max_{i\le j}\frac{R_{ii}}{R_{jj}},\qquad
  \lfspread(R)=\log_2\fspread(R),\qquad
  \Pot(R)=\sum_{i=1}^{n-1}(n-i)\log_2 R_{ii}.
\]
Exact LLL updates leave both nonincreasing \cite[Definition 3]{ZWW26}.

\paragraph{Condition measures.}
For nonsingular $A$ put $\kcol(A)=\inf_D\kappa_2(AD)$ and
$\krow(A)=\inf_D\kappa_2(DA)$, the infima over positive diagonal $D$, and
$\cond_1(A)=\norm{\,\lvert A\rvert\lvert A^{-1}\rvert\,}_1$. One has
$\kcol(A)/n\le\cond_1(A)\le n\,\kcol(A)$ \cite[(A.1)]{ZWW26}.

\paragraph{Hermite normal form.}
For nonsingular $B$ there is a unique unimodular $U_0$ with $H=BU_0$ upper
triangular, $H_{ii}>0$ and $0\le H_{ji}<H_{jj}$ for $j<i$. The reduction is
modulo the diagonal entry of the entry's own row because adding a multiple of
column $j$ to column $i$, with $j<i$, changes the entry $(j,i)$ by a multiple of
$H_{jj}$. We have $\prod_i H_{ii}=\dt$ and $\lat(H)=\lat(B)$.

\paragraph{Cost model.}
We count bit operations on a logarithmic-cost RAM with quasi-linear integer
arithmetic. Multiplying two order-$m$ matrices of $u$-bit integers costs
$\so(m^{\omega+o(1)}u)$; the constructive bound $\omega\le9/4$ of \cite{Pass26}
may be substituted throughout. Following \cite[\S2.2]{ZWW26}, integer entries are
accessed by sign, exponent and leading significand bits, with exponents stored
separately and processed exactly.

\section{The Hermite form as preprocessing}\label{sec:tri}

\begin{lemma}[A triangular basis is its own QR factor]\label{lem:selfqr}
Let $H\in\Z^{n\times n}$ be upper triangular with $H_{ii}>0$. Then $Q=I_n$ and
$R=H$ is the QR factorization of $H$ with positive diagonal. Consequently
$\norm{h^*_i}_2=H_{ii}$, the Gram--Schmidt factorization is $H=WU$ with
$W=\diag(H_{11},\dots,H_{nn})$ and $U=W^{-1}H$, and
\begin{equation}\label{eq:sigmainit}
  \lfspread(H)\le\log_2\hmax\le\log_2\lvert\det H\rvert .
\end{equation}
If moreover $0\le H_{ji}<H_{jj}$ for $j<i$, then $\norm{H}_{\max}=\hmax$ and
$\lvert\mu_{ji}\rvert<1$ for all $j<i$.
\end{lemma}

\begin{proof}
An upper triangular matrix with positive diagonal is its own $R$-factor, and the
QR factorization with positive diagonal is unique, so $R_{ii}=H_{ii}$ and
$h^*_i=H_{ii}e_i$, which gives $W$ and $U$. For \eqref{eq:sigmainit}, each
$H_{jj}$ is a positive integer, so $\max_{i\le j}H_{ii}/H_{jj}\le\hmax\le\prod_i
H_{ii}$. Under the reduction condition every off-diagonal entry satisfies
$H_{ji}<H_{jj}\le\max_k H_{kk}$, which gives $\norm{H}_{\max}$, and
$\lvert\mu_{ji}\rvert=H_{ji}/H_{jj}<1$.
\end{proof}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:kcol}}]
The reduction condition $0\le H_{ji}<H_{jj}$ for $j<i$ is the hypothesis of
\cite[Lemma 12]{SMSV14} with $\eta=1$, and that lemma gives
$\cond(H)\le n2^{\,n}\max_{i,j}H_{ii}/H_{jj}$. Every $H_{jj}$ is a positive
integer, so $\min_j H_{jj}\ge1$ and the ratio is at most $\hmax$. We give the
argument in full, to fix the norm convention of \cite[(A.1)]{ZWW26} and because
only the last step is specific to lattices.

Write $H=D(I+N)$ with $D=\diag(H_{11},\dots,H_{nn})$ and $N_{ji}=H_{ji}/H_{jj}$
for $j<i$, so $N$ is strictly upper triangular with entries in $[0,1)$. Since $D$
is a positive diagonal matrix, $\lvert H\rvert=D\lvert I+N\rvert$ and $\lvert
H^{-1}\rvert=\lvert(I+N)^{-1}\rvert D^{-1}$, whence
\[
  \lvert H\rvert\,\lvert H^{-1}\rvert
  \ =\ D\,X\,D^{-1},
  \qquad
  X=\lvert I+N\rvert\,\lvert(I+N)^{-1}\rvert,
\]
so the $(i,j)$ entry equals $(H_{ii}/H_{jj})X_{ij}$. The entries of $\lvert
I+N\rvert$ are at most $1$. Expanding $(I+N)^{-1}=\sum_{k\ge0}(-N)^k$ and
counting increasing chains gives $\lvert(N^k)_{ij}\rvert\le\binom{j-i-1}{k-1}$
for $i<j$, so
$\lvert((I+N)^{-1})_{ij}\rvert\le\sum_{k\ge1}\binom{j-i-1}{k-1}=2^{\,j-i-1}
\le2^{\,n-2}$, with diagonal entries $1$. Hence $X_{ij}\le n2^{\,n-2}$. As
$H_{jj}\ge1$, every entry of $\lvert H\rvert\lvert H^{-1}\rvert$ is at most
$n2^{\,n-2}\hmax$, and a column sum is at most $n$ times that. This bounds
$\cond_1(H)$, and $\kcol(H)\le n\cond_1(H)$ bounds the rest.
\end{proof}

Lemma~\ref{lem:kcol} is what makes triangular preprocessing worth its cost. By
Proposition~\ref{prop:kcolworst} an arbitrary input may have
$\kcol(B)=2^{\Theta(n\beta)}$, with no way to tell in advance; the lemma replaces
it by a basis of the same lattice whose conditioning is bounded by a quantity
read off the diagonal.

\begin{remark}[Attribution]\label{rem:attrib}
The triangular part of Lemma~\ref{lem:kcol} is \cite[Lemma 12]{SMSV14}
specialized to $\eta=1$. For upper triangular invertible $B$ with
$\lvert b_{ji}\rvert\le\eta\lvert b_{jj}\rvert$ whenever $j<i$, that lemma gives
$\cond(B)\le2n(1+\eta)^{\,n-1}\max_{i,j}\lvert b_{ii}\rvert/\lvert b_{jj}\rvert$,
with a constant slightly better than the one above. What is added here is that
the pivots of a Hermite form are positive integers, so the ratio
$\max_{i,j}H_{ii}/H_{jj}$ collapses to $\hmax$. The estimate thereby becomes a
bound on the lattice rather than on the diagonal balance of the basis, which is
what Theorem~\ref{thm:main} needs and what \eqref{eq:zww} does not provide.
\end{remark}

\begin{lemma}[Potential budget]\label{lem:pot}
With $H$ as in Lemma~\ref{lem:selfqr}, $\Pot(H)\le n\log_2\lvert\det H\rvert$.
For $H$ the Hermite form of $B$, Hadamard's inequality gives
$\Pot(H)\le n^2(\beta+\tfrac12\log_2 n)=O(n^2\beta)$, and the total potential
decrease along any chain of exact QR transitions started at $H$ is $O(n^2\beta)$.
\end{lemma}

\begin{proof}
Every $\log_2 H_{ii}\ge0$ and $n-i\le n$, so $\Pot(H)\le n\sum_i\log_2
H_{ii}=n\log_2\lvert\det H\rvert$, and $\log_2\dt\le n(\beta+\tfrac12\log_2 n)$.
By the suffix-minimum inequality of \cite[(3.3)]{ZWW26} the log diagonals of any
later factor are bounded below by the suffix minima of the initial profile, which
are nonnegative, so $\Pot(H)-\Pot(R_t)\le\Pot(H)$.
\end{proof}

This is a factor $n$ better than the generic bound $n(n-1)\bar\sigma/2$ of
\cite[Lemma 2]{ZWW26}, which for $\bar\sigma=\Theta(n\beta)$ is
$\Theta(n^3\beta)$.

\section{The algorithm}\label{sec:main}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}}]
The algorithm has two steps, the second being \cite[Algorithm 6]{ZWW26} run
without modification.

\begin{enumerate}[label=\textbf{Step \arabic*.},leftmargin=*,wide]
  \item \emph{Triangularize.} Compute the explicit Hermite form $H=BU_0$ by
    \cite[Theorem 1.2(2)]{ZW26}. A nonsingular square matrix has full column
    rank, so the form is returned explicitly and deterministically in
    $\so(n^{\omega+o(1)}\beta)$ bit operations. It occupies $O(n^2(\beta+\log
    n))$ bits, since $\sum_i\log_2 H_{ii}=\log_2\dt$ and each off-diagonal entry
    is bounded by the diagonal entry of its row \cite[\S1.1]{ZW26}.
  \item \emph{Reduce.} Run $\mathrm{Root}$ of \cite[Algorithm 6]{ZWW26} on $H$
    with parameters $\delta$ and $\varepsilon_{\mathrm{out}}$.
\end{enumerate}

Correctness is immediate: $U_0$ is unimodular, so $\lat(H)=\lat(B)$, and the
guarantees are those of \cite[Theorems 2 and 6]{ZWW26} applied to the nonsingular
integer input $H$.

For the cost, \cite[Theorem 6]{ZWW26} bounds Step 2 by
\[
  \so\Bigl(n^{\omega}\bigl[(1+\log\kcol(H))\delta^{-3}
  (1+\log(1/\delta))^{O(1)}+\log(1/\varepsilon_{\mathrm{out}})\bigr]\Bigr)
  \ =\ \so\bigl(n^{\omega}(1+\log\kcol(H))\bigr)
\]
for fixed $\delta$ and $\varepsilon_{\mathrm{out}}$, and Lemma~\ref{lem:kcol}
gives $\log\kcol(H)=O(\log_2\hmax+n)$. Adding Step 1 gives the first bound, and
$\hmax\le\dt\le2^{n\beta}$ the containment.

For the dovetailed form, run the initialization of \cite[Algorithm 3]{ZWW26} on
$B$ and the Hermite route against a shared bit budget, doubling the budget until
one finishes, and reduce from whichever basis has the smaller entry bound. This
costs at most twice the smaller of the two, up to logarithmic overhead. The two
routes return transforms relative to different bases: the direct route gives
$U'$ with $C=BU'$, the Hermite route gives $U$ with $C=HU$. Converting one into
the other requires $U_0=B^{-1}H$, which by Theorem~\ref{thm:lower} can take
$\Omega(n^3\beta)$ bits to write down, so the dovetailed bound is stated for the
reduced basis together with whichever transform the winning route supplies.
\end{proof}

\begin{remark}\label{rem:tight}
The bound is tight for this analysis. A generic integer matrix has Hermite form
$\diag(d,1,\dots,1)$ up to off-diagonals with $d=\dt=2^{\Theta(n\beta)}$, so
$\log\kcol(H)=\Theta(n\beta)$ is attained, and by Proposition~\ref{prop:qary} the
estimate of Lemma~\ref{lem:kcol} cannot be improved beyond its additive $O(n)$.
Whether the algorithm itself spends that much on such input is not settled by
\cite[Theorem 5]{ZWW26} in either direction.

Lemma~\ref{lem:selfqr} is not used in the proof, which needs only $\kcol$: the
column sorting inside $\mathrm{Root}$ already bounds the initial forward spread
by $\sqrt2\,\kcol(H)$ \cite[Theorem 3]{ZWW26}. We record it because it
identifies the mechanism, gives the Gram--Schmidt data of $H$ in closed form, and
is used in Theorem~\ref{thm:lower}.
\end{remark}

\subsection{Output quality}\label{sec:quality}

Since $\lat(H)=\lat(B)$, the successive minima and the determinant are unchanged
and the guarantees of \cite[Theorem 2]{ZWW26} transfer verbatim. Throughout,
$a=\tfrac12\log_2(4/3)+2\delta$ as in Theorem~\ref{thm:main}.

\begin{proposition}[Inherited guarantees]\label{prop:quality}
Let $C=HU=[c_1,\dots,c_n]$ be the exact basis underlying the output of
Theorem~\ref{thm:main} and let $C=QR$ be its QR factorization with positive
diagonal. Then
\[
  \max_{1\le i\le j\le n}\frac{\norm{c^*_i}_2}{\norm{c^*_j}_2}\le2^{a(n-1)},
  \quad
  \norm{c^*_i}_2\le2^{a(n-1)}\lambda_i(\lat(B))\ (i\le n),
  \quad
  \kcol(R)\le2^{O(n\log n)} .
\]
In particular $\norm{c_1}_2\le2^{a(n-1)}\lambda_1(\lat(B))$ and
$\norm{c_1}_2\le2^{a(n-1)}\det\lat(B)^{1/n}$.
\end{proposition}

\begin{proof}
The three displayed bounds are \cite[Theorem 2]{ZWW26} applied to the input $H$,
whose lattice is $\lat(B)$. For the last, the spread bound gives
$\norm{c_1}_2=R_{11}\le2^{a(n-1)}R_{jj}$ for every $j$, so
$R_{11}^{\,n}\le2^{a(n-1)n}\prod_j R_{jj}=2^{a(n-1)n}\det\lat(B)$.
\end{proof}

The bound on $\kcol(R)$ is an addition over classical LLL rather than a
weakening: it is what makes Babai's nearest-plane algorithm numerically stable on
the output, with approximation factor $\sqrt n\,\fspread(R)$ in exact arithmetic
and $(1+\tau)\sqrt n\,\fspread(R)$ in finite precision \cite[\S2.3 and Appendix
F.3]{ZWW26}.

Two properties are \emph{not} supplied. The reduction criterion is the forward
spread together with Seysen reduction, so the output is Seysen-reduced rather
than size-reduced, and the bound on $\norm{c^*_i}_2$ does not by itself bound
$\norm{c_i}_2$. And the basis is returned numerically. Both are repaired below.

\begin{corollary}[Exact output]\label{cor:exact}
Every entry of $C$ has $O(\beta+n\log n)$ bits, and $C$ can be formed exactly
within the bound of Theorem~\ref{thm:main}.
\end{corollary}

\begin{proof}
The columns of $B$ are $n$ independent lattice vectors, so
$\lambda_n(\lat(B))\le\sqrt n\max_i\norm{b_i}_2$ and
Proposition~\ref{prop:quality} gives $\norm{c^*_i}_2\le2^{\beta+O(n)}$. The
output norm bound \cite[(3.19)]{ZWW26} gives $\lvert
R_{ji}\rvert\le2^{O(n\log n)}R_{ii}$, whence $\norm{c_i}_2\le2^{\beta+O(n\log
n)}$ and the claim on entries.

Now run the algorithm with
$\varepsilon_{\mathrm{out}}=2^{-(\beta+c_0n\log n)}$ for a suitable absolute
constant $c_0$. The similarity guarantee \cite[(3.15)]{ZWW26} holds with the
identity orthogonal factor, so
$\norm{(C-\widetilde C)e_j}_2\le\varepsilon_{\mathrm{out}}\norm{Ce_j}_2<1/2$ for
every $j$, and $C=\lfloor\widetilde C\rceil$ entrywise. By \cite[(3.27)]{ZWW26}
the change of $\varepsilon_{\mathrm{out}}$ adds
$\so(n^{\omega}\log(1/\varepsilon_{\mathrm{out}}))=\so(n^{\omega}(\beta+n\log
n))$, within the bound of Theorem~\ref{thm:main}.

Alternatively, on the Hermite route, form the product. Each entry of row $j$ of
$H$ is bounded by
$H_{jj}$, so the row bit lengths sum to $\log_2\dt+O(n)$, and the significands of
$U$ have $\so(1+\log\kcol(H))=\so(\log\dt+n)$ bits \cite[\S C.1]{ZWW26}; the
exact-product rule of \cite[\S2.2]{ZW26} then gives
$\so(n^{\omega+o(1)}(\log\dt+n))$.
\end{proof}

\begin{corollary}[Size-reduced output]\label{cor:sizered}
A size-reduced basis of $\lat(B)$ satisfying the bounds of
Proposition~\ref{prop:quality} and, in addition,
\[
  \norm{c_i}_2\le\sqrt n\,2^{a(n-1)}\lambda_i(\lat(B))\qquad(1\le i\le n),
\]
can be computed in
$\so\bigl(n^{\omega+o(1)}\beta+n^{\omega}(\log\dt+n)+n^3\beta\bigr)$ bit
operations, hence within $\so(n^{\omega+1+o(1)}\beta)$.
\end{corollary}

\begin{proof}
Form $C$ by Corollary~\ref{cor:exact} and apply \cite[Theorem 6]{LiQR26}, which
costs $\so(n^3b)$ on a square input of entry bit length $b$; here
$b=O(\beta+n\log n)$, so the extra cost is $\so(n^3\beta)$ under
$\beta=\Omega(n)$, and $n^3\beta\le n^{\omega+1}\beta$ since $\omega\ge2$. Size
reduction changes neither the lattice nor the Gram--Schmidt vectors
\cite[(16)]{LiQR26}, so Proposition~\ref{prop:quality} is preserved, and for a
size-reduced basis $\norm{c_i}_2^2=\sum_{j\le
i}\mu_{ji}^2\norm{c^*_j}_2^2\le n\max_j\norm{c^*_j}_2^2$.
\end{proof}

\begin{remark}[Comparison of quality with \cite{NS16}]\label{rem:hermite}
The two guarantees are of different kinds. Proposition~\ref{prop:quality} bounds
$\norm{c^*_i}_2$ against $\lambda_i$ for every $i$, which \cite{NS16} does not
provide; \cite{NS16} guarantees
$\norm{c_1}_2\le(1+c)(4/3)^{(n-1)/4}\det\lat(B)^{1/n}$, whereas
Proposition~\ref{prop:quality} gives
$2^{a(n-1)}=(4/3)^{(n-1)/2}2^{2\delta(n-1)}$, the square of it. In root Hermite
factors that is $(4/3)^{1/2}2^{2\delta}\approx1.1547$ against
$(4/3)^{1/4}\approx1.0746$, or $\alpha=16/9$ rather than $\alpha=4/3$ in the
usual parameterization $\alpha^{1/4}$.

The loss arises because \cite[Theorem 2]{ZWW26} bounds the forward spread
globally rather than between consecutive indices. Profile-reducedness
\cite[(3.1)]{ZWW26} does hold on every dyadic block $J\in T(I)$, and the blocks
of order two give $R_{ii}/R_{i+1,i+1}\le2^{a_2}$ for the dyadic pairs; whether
telescoping over the dyadic hierarchy recovers $(4/3)^{1/4}$ is
Question~\ref{q:hermite}.
\end{remark}

\begin{remark}[Insensitivity to the quality parameter]\label{rem:insens}
Weakening the output requirement within the LLL range does not improve the
complexity. The common target $\norm{c_1}_2\le2^{(n-1)/4}\det\lat(B)^{1/n}$ ---
equivalently $(2^{1/4},r)$-reducedness at $r=1$ in the sense of
\cite[Definition 2]{LW23}, which by Pataki--Tural \cite{PT08} every LLL-reduced
basis satisfies for every $r$ --- already follows from
Proposition~\ref{prop:quality} whenever
\[
  \delta\ \le\ \tfrac12\bigl(\tfrac14-\tfrac12\log_2(4/3)\bigr)\ \approx\ 0.0212,
\]
a constant; the only cost parameter affected is
$\delta^{-3}(1+\log(1/\delta))^{O(1)}$ in \cite[(3.27)]{ZWW26}.

The reason is structural. In the decomposition
$\so(n^{\omega}\bar\sigma_{\mathrm{entry}})
+\so(\gamma^{-3}n^{\omega-2}\Delta\Pot)$ of \cite[Theorem 5]{ZWW26}, weakening
the target reduces the potential that must be shed, which affects only the second
term; and that term is already $\so(n^{\omega}\beta)$ by Lemma~\ref{lem:pot}. The
excess factor $n$ sits in $\bar\sigma_{\mathrm{entry}}=O(1+\log\kcol(H))$, a
property of the \emph{input} paid before any round is attempted, so no relaxation
of the output can remove it. Contrast the regime of \cite{KS01}, where accepting
the much weaker guarantee $2^{O(n\log n)}\det\lat(B)^{1/n}$ does buy a factor of
dimension, at the price of a second factor of $\beta$.
\end{remark}

\subsection{$q$-ary lattices}\label{sec:qary}

A lattice $\lat\subseteq\Z^n$ is \emph{$q$-ary} if $q\Z^n\subseteq\lat$. These
are the lattices of SIS, LWE and NTRU, and they are the best case for
Theorem~\ref{thm:main}, because $q$ alone constrains the pivots of the Hermite
form however large the determinant.

\begin{lemma}[Hermite forms of $q$-ary lattices]\label{lem:qary}
Let $q\ge2$ and let $H$ be the Hermite form of a lattice $\lat$ with
$q\Z^n\subseteq\lat\subseteq\Z^n$. Then $H_{ii}\mid q$ for every $i$, so
$\hmax\le q$ and $\log\kcol(H)\le\log_2 q+n+3\log_2 n$. If $q$ is prime, put
$P=\{i:H_{ii}=1\}$ and $k=\lvert P\rvert$. Then $He_i=qe_i$ for every $i\notin
P$, so $H_{ji}\ne0$ forces $H_{jj}=q$ and $i\in P$; moreover
$\det\lat=q^{\,n-k}$ and
\[
  \cond_1(H)<2nq,
  \qquad
  \log\kcol(H)<\log_2 q+2\log_2 n+1 .
\]
\end{lemma}

\begin{proof}
Fix $i$. As $qe_i\in\lat$ we may write $qe_i=Hx$ with $x\in\Z^n$. Reading the
coordinates of $Hx$ from the $n$-th downwards and using that $H$ is upper
triangular with positive diagonal gives $x_m=0$ for $m>i$, after which
coordinate $i$ reads $H_{ii}x_i=q$. Hence $H_{ii}\mid q$, and
Lemma~\ref{lem:kcol} gives the first bound.

Let $q$ be prime, so every $H_{ii}\in\{1,q\}$, and let $V=\lat/q\Z^n$, a
subspace of $\mathbb{F}_q^n$. Then $\det\lat=\prod_i H_{ii}=q^{\,n-k}$ and
$\lvert V\rvert=q^n/\det\lat=q^k$, so $\dim V=k$. A row $j$ with $H_{jj}=1$ has
$H_{ji}=0$ for every $i>j$, by the reduction condition $0\le H_{ji}<H_{jj}$;
hence for $p\in P$ the reduction $He_p\bmod q$ carries a $1$ in coordinate $p$
and a $0$ in every other coordinate of $P$. These $k$ elements of $V$ are
independent, so they are a basis of it, and an element of $V$ vanishing on every
coordinate of $P$ is zero. Now let $i\notin P$. Then $He_i\bmod
q=\sum_{j<i}H_{ji}e_j$ lies in $V$ and vanishes on $P$, so it is zero: each
$H_{ji}$ is a multiple of $q$, hence $0$ because $0\le H_{ji}<H_{jj}\le q$. Thus
$He_i=qe_i$.

Write $H=D(I+N)$ as in the proof of Lemma~\ref{lem:kcol}. Every surviving entry
of $N$ runs from an index outside $P$ to one inside it, so $N^2=0$,
$(I+N)^{-1}=I-N$ and $\lvert I+N\rvert\lvert I-N\rvert=I+2\lvert N\rvert$. The
$(j,i)$ entry of $\lvert H\rvert\lvert H^{-1}\rvert=D(I+2\lvert N\rvert)D^{-1}$
is therefore $2(H_{jj}/H_{ii})N_{ji}=2H_{ji}<2q$, a column sum is less than
$2nq$, and $\kcol(H)\le n\cond_1(H)$ finishes.
\end{proof}

\begin{corollary}[Cost on $q$-ary input]\label{cor:qary}
Let $B\in\Z^{n\times n}$ be any basis of a lattice $\lat$ with
$q\Z^n\subseteq\lat\subseteq\Z^n$. Then Theorem~\ref{thm:main} runs in
\[
  \so\bigl(n^{\omega+o(1)}\beta+n^{\omega}(\log_2 q+n)\bigr)
  \quad\text{bit operations,}
\]
and in $\so(n^{\omega+o(1)}\beta+n^{\omega}\log_2 q)$ for $q$ prime. If moreover
$\det\lat=q^{\Omega(n)}$, as for SIS, LWE and NTRU, both bounds are
$\so(n^{\omega+o(1)}\beta)$: matrix multiplication time, a factor $n^{1-o(1)}$
below Theorem~\ref{thm:main} in general and $n^{4-\omega}$ below \cite{NS16}.
\end{corollary}

\begin{proof}
Substitute Lemma~\ref{lem:qary} for Lemma~\ref{lem:kcol} in the proof of
Theorem~\ref{thm:main}. For the last claim, Hadamard's inequality gives
$q^{\,n-k}=\det\lat\le\prod_i\norm{b_i}_2\le2^{n\beta}$, so
$\log_2 q\le n\beta/(n-k)=O(\beta)$ once $n-k=\Omega(n)$. For prime $q$ no
additive $n$ appears, so the conclusion does not use $\beta=\Omega(n)$ and holds
in particular at the polynomial moduli of lattice-based cryptography, where
$\beta=\Theta(\log n)$.
\end{proof}

\begin{remark}\label{rem:qarynew}
On the standard $q$-ary basis the gain is not over \cite{ZWW26}: that basis is
its own Hermite form, so Lemma~\ref{lem:qary} bounds $\kcol(B)$ directly and
\eqref{eq:zww} already gives $\so(n^{\omega}\beta)$. What the Hermite step adds
is that the bound attaches to the \emph{lattice} and not to the basis supplied.
An arbitrary basis of a $q$-ary lattice may have $\kcol(B)=2^{\Theta(n\beta)}$ by
Proposition~\ref{prop:kcolworst}, and \eqref{eq:zww} then costs
$\so(n^{\omega+1}\beta)$ where Corollary~\ref{cor:qary} costs
$\so(n^{\omega+o(1)}\beta)$. Since NTRU lattices are $q$-ary, the corollary gives
an unconditional matrix-multiplication-time bound on the family for which the
Gram--Schmidt heuristic of \cite{KEF21} is known to fail.
\end{remark}

\section{The limits of the method}\label{sec:limits}

Lemma~\ref{lem:kcol} leaves a dependence on $\hmax$. We show that the dependence
is real, and identify what the Hermite form does control.

\begin{lemma}[Row conditioning of a Hermite form]\label{lem:krow}
Let $T\in\Z^{n\times n}$ be triangular with $T_{ii}\ge1$ and every off-diagonal
entry bounded in modulus by the diagonal entry of its own row. Then
$\krow(T)\le n^2 2^{\,n-2}$.
\end{lemma}

\begin{proof}
Put $D=\diag(T_{ii}^{-1})$ and $M=DT$, so $M=I+N$ with $N$ triangular, zero
diagonal and $\lvert N_{ij}\rvert\le1$; hence $\norm{M}_2\le\norm{M}_F\le n$. As
in the proof of Lemma~\ref{lem:kcol}, $\lvert(M^{-1})_{ij}\rvert\le
2^{\lvert i-j\rvert-1}\le2^{\,n-2}$, so $\norm{M^{-1}}_2\le n2^{\,n-2}$.
\end{proof}

So a Hermite form is uniformly well conditioned after row scaling, with no
dependence on the pivots at all; the pivots reappear only on passing to column
scaling. This is not an artifact of how Lemma~\ref{lem:kcol} was proved, because
the dependence is attained.

\begin{proof}[Proof of Proposition~\textup{\ref{prop:qary}}]
Write $HD=\bigl(\begin{smallmatrix}u&kv\\0&v\end{smallmatrix}\bigr)$ with
$u=qd_1>0$ and $v=d_2>0$, which exhausts the positive diagonal scalings. Then
$\sigma_{\max}\sigma_{\min}=uv$ and
$\sigma_{\max}^2+\sigma_{\min}^2=\norm{HD}_F^2=u^2+v^2(1+k^2)$, so with
$\kappa=\sigma_{\max}/\sigma_{\min}$,
\[
  \kappa+\kappa^{-1}=\frac{u^2+v^2(1+k^2)}{uv}\ \ge\ 2\sqrt{1+k^2},
\]
with equality at $u=v\sqrt{1+k^2}$. Solving $\kappa+\kappa^{-1}=2\sqrt{1+k^2}$
with $\kappa\ge1$ gives $\kappa=k+\sqrt{1+k^2}$. The row bound follows from
Lemma~\ref{lem:krow}, or directly from $D=\diag(q^{-1},1)$.
\end{proof}

Since the column-scaled condition number is what governs the precision of a QR
factorization \cite{CSV12,SMSV14}, and hence of \cite{ZWW26},
Lemma~\ref{lem:krow} cannot be substituted for Lemma~\ref{lem:kcol}. The Hermite
form is therefore a \emph{reduction} of the condition number to a computable
quantity, not an elimination of it, and on input that is already well conditioned
it is a pessimization.

\begin{proof}[Proof of Proposition~\textup{\ref{prop:incomp}}]
For $B_n^{(1)}$ take a basis that is already reduced, of a lattice of determinant
$2^{\Theta(n\beta)}$ whose Hermite form has a pivot of $\Theta(n\beta)$ bits; a
reduced basis satisfies $\kcol\le2^{O(n\log n)}$ by \cite[Theorem 2]{ZWW26}. Then
\eqref{eq:zww} is $\so(n^{\omega+1})$ while Theorem~\ref{thm:main} gives
$\so(n^{\omega+1}\beta)$.

For $B_n^{(2)}$ take $B=I_n-tJ$ with $t=2^{\beta-1}$ and $J_{ij}=[\,i<j\,]$, the
family of Theorem~\ref{thm:lower}. Then $\det B=1$, so its Hermite form is $I_n$
and Theorem~\ref{thm:main} gives $\so(n^{\omega+o(1)}\beta+n^{\omega+1})$, which
is $\so(n^{\omega+o(1)}\beta)$ under $\beta=\Omega(n)$; whereas
$\cond_1(B)=2^{\Theta(n\beta)}$ by the computation in the proof of
Theorem~\ref{thm:lower}, so \eqref{eq:zww} is $\so(n^{\omega+1}\beta)$.
\end{proof}

\section{Lower bounds and optimality}\label{sec:opt}

We do not believe $\so(n^{\omega+1}\beta)$ is worst-case optimal for computing
the reduced basis. For the transform, by contrast, a cubic lower bound is
unconditional.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:lower}}]
Let $t=2^{\beta-1}\ge2$, let $J_{ij}=1$ for $i<j$ and $0$ otherwise, and put
$B=I_n-tJ$, so $\norm{B}_{\max}=t<2^{\beta}$ and $B$ is unit upper triangular.
This is the family of \cite[\S8.6]{LiQR26}.

(i) By Lemma~\ref{lem:selfqr}, $b^*_i=e_i$ and $\norm{b^*_i}_2=1$ for every $i$,
so the profile is constant and the Lov\'asz condition
$\delta\norm{b^*_i}_2^2\le\mu_{i+1,i}^2+1$ holds at every index for every
$\delta\in(1/4,1)$.

(ii) Since $\det B=1$ and $B$ is integral, $\lat(B)=\Z^n$, of which $I_n$ is an
LLL-reduced basis.

(iii) Expanding $B^{-1}=\sum_{k\ge0}(tJ)^k$ and using
$(J^k)_{ij}=\binom{j-i-1}{k-1}$ for $j-i\ge k$ gives, for $i<j$,
\[
  S_{ij}=(B^{-1})_{ij}=\sum_{k\ge1}t^k\binom{j-i-1}{k-1}=t(1+t)^{\,j-i-1}.
\]
Since $\log_2(1+t)\ge\beta-1$, every entry with $j-i\ge n/2$ has at least
$(\beta-1)(n/2-1)$ bits, and there are $\Omega(n^2)$ such pairs for $n\ge4$, so
writing $S$ needs $\Omega(n^3\beta)$ bits. The same computation gives
$(\lvert B\rvert\lvert B^{-1}\rvert)_{1n}\ge t(1+t)^{\,n-2}$, hence
$\cond_1(B)=2^{\Theta(n\beta)}$.
\end{proof}

The algorithm of Theorem~\ref{thm:main} returns a unimodular $U$ with $C=HU$; the
transform relating $B$ to $C$ additionally requires $U_0=B^{-1}H$, which on the
family above is $B^{-1}$ itself. The difficulty lies entirely in the certificate:
the input is Lov\'asz-reduced with a flat profile, the output is the identity,
and only the matrix connecting them is large. The two output conventions are thus
separated here by a factor $\Omega(n\beta)$. The same phenomenon underlies the
$\Theta(n^3b)$ optimality results for exact QR and Gram--Schmidt \cite[Theorem 1,
Corollary 5]{LiQR26}, for exact size reduction \cite[Theorem 6, \S8.6]{LiQR26}
and for the integer inverse \cite[Theorem 1]{LiInv26}.

\paragraph{The basis alone.}
Here the picture is much weaker. Any correct algorithm must read essentially all
of the input, since flipping one low-order bit of one entry changes the lattice
and generically changes the reduced basis. This gives $\Omega(n^2\beta)$, the
same order as the output by Corollary~\ref{cor:exact}, and we know of no better
bound. The embedding of matrix multiplication into exact size reduction
\cite[\S10.5]{LiQR26} does not transfer: it uses a diagonal block of magnitude
$m>2r2^{2b}$ so that the product survives as a matrix of entries with
$\lvert\mu\rvert<1/2$, and the resulting profile is decreasing, so that basis is
not LLL-reduced; with a flat profile the same construction has its product
reduced away modulo the diagonal. More generally, an LLL-reduced basis has
$\lvert\mu_{ji}\rvert\le1/2$, so a large product cannot survive as an entry of
the output.

\paragraph{No information-theoretic barrier.}
By \cite[Theorem 2]{ZWW26} the output of reduction satisfies
$\kcol(R)\le2^{O(n\log n)}$, so \emph{every} lattice has a basis whose
column-scaled condition number is $2^{O(n\log n)}$, independent of $\beta$. The
quantity that forces the precision is therefore never intrinsically
$\Theta(n\beta)$ for the lattice, but only for the particular basis handed to the
reducer. The excess factor $n$ in Theorem~\ref{thm:main} is an algorithmic
matter, not a complexity barrier.

\paragraph{The pre-conditioning question.}
After the Hermite step the cost splits as
$\so(n^\omega\bar\sigma_{\mathrm{entry}})+\so(\gamma^{-3}n^{\omega-2}\Delta\Pot)$,
and Lemma~\ref{lem:pot} already makes the second term $\so(n^\omega\beta)$. The
entire excess is the first term, which in \cite[Theorem 5]{ZWW26} is the weight
of the first recursion tree, every call of which is charged at the entry
precision. This isolates Question~\ref{q:precond}, an affirmative answer to which
gives $\so(n^{\omega}\beta)$ overall. The approach is viable in practice:
\cite{KEF21} use Seysen's reduction \cite{Sey93} for exactly this purpose, and
\cite{DPS25} report that it is what allows their implementation to handle larger
dimensions without multiprecision. Seysen reduction minimizes a condition-number
functional rather than a profile functional, which is the quantity at issue, and
\cite{ZWW26} already use a scaled variant internally. What is missing is a
provable bit-complexity bound for Seysen-type pre-conditioning on arbitrary
integer input.

\section{Two related observations}\label{sec:remarks}

\subsection{When the block projection method applies}

The compact factorization of \cite[Theorem 3(ii)]{LiQR26} costs
$\so_\varepsilon(n^{\theta-1}H_G)$ per row block with $\theta=9/4+\varepsilon$,
where $H_G=h+\max_i\lceil\log_2(1+\Delta_i)\rceil$,
$h=\beta+\lceil\log_2(2n)\rceil$ and $\Delta_i=\det(B_i\tp B_i)$ for the leading
$i$ columns. Since $\log_2\Delta_i=2\sum_{j\le i}\log_2\norm{b^*_j}_2$, the
parameter measures the largest prefix volume rather than reducedness, and is
small exactly when every prefix volume is small: for reduced bases of lattices of
determinant $2^{O(h)}$ --- knapsack, unimodular and Coppersmith bases, precisely
the regime in which the transform of Theorem~\ref{thm:lower} is expensive ---
and never for $q$-ary bases. As \cite[\S6.4]{LiQR26} observes with $A=2I_n$,
where $\Delta_i=4^i$ while the output entries have constant length, $H_G$ bounds
the precision of the block method but need not measure the output.

The potential of generic slide reduction,
$\tau(B)=\prod_i\vol(B_{[1,ik+q]})^2/m_{ik+q}(\lat)^2$ of \cite[\S3.2]{LW23}, is
built from the same prefix volumes but normalized by the Rankin minima, hence
invariant under scaling of the lattice. It therefore does not bound $H_G$, and
the estimate $\log\tau(B_0)\le(p-1)n^2$ for LLL-reduced input \cite[Theorem
4]{LW23} carries no information about $\Delta_i$.

\subsection{An unconditional round bound at the merge}

The round bound of \cite[Theorem 4]{ZWW26} exists to force, in every failed
round, a potential decrease of order $n\gamma\max\{1,(n\gamma)^2\}$, and thereby
to discharge the two heuristics of \cite[\S4.3]{RH23}. The dynamic analysis of
\cite[Theorem 5]{LW23} yields a round bound of the same shape directly, with no
potential-charging argument and no dependence on $\log\norm{B_0}$.

That analysis needs an LLL-reduced input in order to invoke
$G(B_0)\le\tfrac14(1,\dots,1)\tp$ of \cite{PT08}, so it cannot be applied at the
root of the recursion. It applies at the \emph{merge}: $\mathrm{Merge}(I,J)$ of
\cite[Algorithm 2]{ZWW26} receives two adjacent blocks already profile-reduced in
the sense of \cite[(3.1)]{ZWW26}, which bounds $G(B_0)\le c'(1,\dots,1)\tp$ with
$c'=O(1)$. The tail estimate of \cite[Proposition 2]{LW23} then survives with a
worse additive constant, and at $p=2$ with $r=\Theta(k)$, where
$(k-r)r=\Theta(n'^2)$, the number of rounds is $O(\log n/\varepsilon)$. Carrying
this into finite precision against the reference chains of \cite[\S3.6]{ZWW26} is
open; the obstruction, if any, is that \cite[Proposition 1]{LW23} is an
inequality between exact log-volumes.

\section{Open questions}\label{sec:open}

\begin{question}\label{q:precond}
Given nonsingular $B\in\Z^{n\times n}$, can one compute in $\so(n^{\omega}\beta)$
deterministic bit operations a basis $B'$ of $\lat(B)$ with
$\log\kcol(B')=O(\beta+n)$? Such a $B'$ exists by \cite[Theorem 2]{ZWW26}, and
the requirement is strictly weaker than reduction since no profile guarantee is
demanded; the content is computing one quickly. An affirmative answer gives
$\so(n^{\omega}\beta)$ for LLL-type reduction. Corollary~\ref{cor:qary} settles
the $q$-ary case, where the Hermite form is itself the pre-conditioner.
\end{question}

\begin{question}
Is there a nontrivial lower bound for computing an LLL-reduced basis alone? In
particular, is the problem at least as hard as integer matrix multiplication in
the same dimension? Section~\ref{sec:opt} explains why the known embedding does
not settle this.
\end{question}

\begin{question}
What is the complexity of returning the transform together with the basis?
Theorem~\ref{thm:lower} gives $\Omega(n^3\beta)$, and no matching upper bound is
known.
\end{question}

\begin{question}\label{q:hermite}
Does the output of \cite[Algorithm 6]{ZWW26} satisfy the sharper Hermite-type
bound $\norm{c_1}_2\le(4/3)^{(n-1)/4+O(1)}\det\lat(B)^{1/n}$ of \cite{NS16}?
Only the global forward-spread bound is stated, which yields the square of it
(Remark~\ref{rem:hermite}); the profile-reducedness \cite[(3.1)]{ZWW26} on every
dyadic block is stronger than the root bound and may suffice.
\end{question}

\begin{question}
Can the dynamic analysis of \cite[Theorem 5]{LW23} be carried into the
finite-precision framework of \cite[\S3.6]{ZWW26}, giving an unconditional
$O(\log n/\varepsilon)$ round bound at every merge and an alternative to
\cite[Theorem 4]{ZWW26}?
\end{question}

\section*{Disclosure of AI assistance}

Anthropic's Claude assisted with the synthesis of the results of
\cite{ZW26,ZWW26,LiQR26,LW23} into the algorithm of Section~\ref{sec:main}, with
the complexity accounting, and with the preparation of this manuscript. The
author is responsible for all claims. The results have not undergone independent
peer review.

\bibliographystyle{alpha}
\bibliography{refs}

@article{LLL82,
  author  = {Lenstra, A. K. and Lenstra, Jr., H. W. and Lov\'asz, L.},
  title   = {Factoring polynomials with rational coefficients},
  journal = {Mathematische Annalen},
  volume  = {261},
  number  = {4},
  pages   = {515--534},
  year    = {1982},
  doi     = {10.1007/BF01457454}
}

@inproceedings{NS16,
  author    = {Neumaier, Arnold and Stehl\'e, Damien},
  title     = {Faster {LLL}-type reduction of lattice bases},
  booktitle = {Proceedings of the 2016 ACM International Symposium on Symbolic
               and Algebraic Computation (ISSAC '16)},
  pages     = {373--380},
  publisher = {ACM},
  year      = {2016},
  doi       = {10.1145/2930889.2930917}
}

@article{NgS09,
  author  = {Nguyen, Phong Q. and Stehl\'e, Damien},
  title   = {An {LLL} algorithm with quadratic complexity},
  journal = {SIAM Journal on Computing},
  volume  = {39},
  number  = {3},
  pages   = {874--903},
  year    = {2009},
  doi     = {10.1137/070705702}
}

@inproceedings{NSV11,
  author    = {Novocin, Andrew and Stehl\'e, Damien and Villard, Gilles},
  title     = {An {LLL}-reduction algorithm with quasi-linear time complexity},
  booktitle = {Proceedings of the Forty-Third Annual ACM Symposium on Theory of
               Computing (STOC '11)},
  pages     = {403--412},
  publisher = {ACM},
  year      = {2011},
  doi       = {10.1145/1993636.1993691}
}

@inproceedings{KS01,
  author    = {Koy, Henrik and Schnorr, Claus-Peter},
  title     = {Segment {LLL}-reduction of lattice bases},
  booktitle = {Cryptography and Lattices (CaLC 2001)},
  series    = {Lecture Notes in Computer Science},
  volume    = {2146},
  pages     = {67--80},
  publisher = {Springer},
  year      = {2001},
  doi       = {10.1007/3-540-44670-2_7}
}

@inproceedings{KEF21,
  author    = {Kirchner, Paul and Espitau, Thomas and Fouque, Pierre-Alain},
  title     = {Towards faster polynomial-time lattice reduction},
  booktitle = {Advances in Cryptology -- CRYPTO 2021},
  series    = {Lecture Notes in Computer Science},
  volume    = {12826},
  pages     = {760--790},
  publisher = {Springer},
  year      = {2021},
  doi       = {10.1007/978-3-030-84245-1_26}
}

@inproceedings{RH23,
  author    = {Ryan, Keegan and Heninger, Nadia},
  title     = {Fast practical lattice reduction through iterated compression},
  booktitle = {Advances in Cryptology -- CRYPTO 2023},
  series    = {Lecture Notes in Computer Science},
  volume    = {14083},
  pages     = {3--36},
  publisher = {Springer},
  year      = {2023},
  doi       = {10.1007/978-3-031-38548-3_1}
}

@misc{ZWW26,
  author       = {Zhou, Yang and Wang, Zhedong and Wang, Mingsheng},
  title        = {Provable lattice reduction in nearly the time of {QR}
                  factorization},
  howpublished = {Cryptology ePrint Archive, Paper 2026/2541},
  year         = {2026},
  note         = {\url{https://eprint.iacr.org/2026/2541}}
}

@misc{ZW26,
  author       = {Zhou, Yang and Wang, Mingsheng},
  title        = {Deterministic {Smith} and {Hermite} forms via {Schur}
                  complements},
  howpublished = {Hexagon:2612.09082v1},
  year         = {2026}
}

@misc{LiInv26,
  author       = {Li, Jianwei},
  title        = {Faster inversion of integer and polynomial matrices},
  howpublished = {Hexagon:2612.07964v1},
  year         = {2026}
}

@misc{LiQR26,
  author       = {Li, Jianwei},
  title        = {Faster exact {QR} decomposition and {Gram}--{Schmidt}
                  orthogonalization over the integers},
  howpublished = {Hexagon:2612.08061v2},
  year         = {2026}
}

@article{LW23,
  author  = {Li, Jianwei and Walter, Michael},
  title   = {Improving convergence and practicality of slide-type reductions},
  journal = {Information and Computation},
  volume  = {291},
  pages   = {105012},
  year    = {2023},
  doi     = {10.1016/j.ic.2023.105012}
}

@inproceedings{SMSV14,
  author    = {Saruchi and Morel, Ivan and Stehl\'e, Damien and Villard, Gilles},
  title     = {{LLL} reducing with the most significant bits},
  booktitle = {Proceedings of the 2014 ACM International Symposium on Symbolic
               and Algebraic Computation (ISSAC '14)},
  pages     = {367--374},
  publisher = {ACM},
  year      = {2014},
  doi       = {10.1145/2608628.2608645}
}

@article{CSV12,
  author  = {Chang, Xiao-Wen and Stehl\'e, Damien and Villard, Gilles},
  title   = {Perturbation analysis of the {QR} factor {$R$} in the context of
             {LLL} lattice basis reduction},
  journal = {Mathematics of Computation},
  volume  = {81},
  number  = {279},
  pages   = {1487--1511},
  year    = {2012},
  doi     = {10.1090/S0025-5718-2012-02545-2}
}

@article{Sey93,
  author  = {Seysen, Martin},
  title   = {Simultaneous reduction of a lattice basis and its reciprocal basis},
  journal = {Combinatorica},
  volume  = {13},
  number  = {3},
  pages   = {363--376},
  year    = {1993},
  doi     = {10.1007/BF01202355}
}

@misc{PT08,
  author       = {Pataki, G\'abor and Tural, Mustafa},
  title        = {On sublattice determinants in reduced bases},
  howpublished = {arXiv:0804.4014},
  year         = {2008}
}

@misc{DPS25,
  author       = {Ducas, L\'eo and Pulles, Ludo N. and Stevens, Marc},
  title        = {Towards a modern {LLL} implementation},
  howpublished = {Cryptology ePrint Archive, Paper 2025/774},
  year         = {2025},
  note         = {\url{https://eprint.iacr.org/2025/774}}
}

@misc{Pass26,
  author       = {Pass, Ryan},
  title        = {Matrix multiplication from polynomial packings: a constructive
                  and elementary proof of {$\omega \le 9/4$}},
  howpublished = {arXiv:2610.28627v2},
  year         = {2026}
}

\end{document}